\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Ordinal maximin shares can be incompatible under a common valuation},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\title{Ordinal maximin shares can be incompatible under a common valuation}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
Agents dividing indivisible goods may agree on every item's value and
still have different claims on the total. Ordinal maximin shares allow
each agent to certify a guarantee by partitioning the goods at a ratio
consistent with her entitlement. We show that these individual
guarantees can be incompatible in a single allocation. With a common
nonnegative additive valuation and positive entitlements, an allocation
meeting all shares is guaranteed for at most two agents. For every
larger agent count we give a counterexample with positive integer item
values and rational entitlements in which every ordinal maximin share
equals the corresponding proportional share. Equal-valued slices of
rectangular grids certify the individual guarantees, while the
entitlement denominators force some agents to use intersecting slices
along different axes.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction}
\label{sec:introduction}

In fair allocation of indivisible goods, a share is a lower bound on
the value an agent should receive, originating with Budish's maximin
share \cite{budish2010} and developed through approximate and weighted
maximin-share guarantees \cite{pw2014,ghodsi2018,farhadi2019,acl2019,bef2021,hssh2022,ag2024}.
Agents with a common valuation agree
on the value of every bundle, so the sum of their lower bounds can be
compared with the total value of the goods. Joint feasibility also
requires that the bundles meeting those bounds be disjoint. We show
that this requirement can fail even when each agent can certify her
full proportional share by an equal-valued partition of the same goods.

Let \(M\) be a finite set of goods, and let \(v\) be the agents' common
additive valuation with \(v(\{g\})\geq 0\) for every \(g\in M\).
Write \(V=v(M)\). Normalize the positive entitlements to
\(q_1,\ldots,q_n\) with \(\sum_i q_i=1\). For an integer \(d\geq 1\), let
\([d]=\{1,\ldots,d\}\) and let \(\Pi(M,d)\) consist of the ordered
partitions of \(M\) into \(d\) bundles, allowing empty bundles.
For \(1\leq\ell\leq d\), define
\[
 F_{\ell,d}
 = \max_{(P_1,\ldots,P_d)\in\Pi(M,d)}
   \ \min_{\substack{J\subseteq[d]\\|J|=\ell}}
   v\!\left(\bigcup_{j\in J}P_j\right).
\]
The ordinal maximin share (OMMS) of agent \(i\) is
\(T_i=\max_{\ell/d\leq q_i} F_{\ell,d}\), where the maximum ranges over
positive integers \(1\leq\ell\leq d\). This is the guarantee from
choosing a partition and receiving its \(\ell\) least valuable bundles.
The maximum is attained because admissible integer pairs exist and
each \(F_{\ell,d}\) is one of finitely many subset values. An OMMS
allocation is a partition \((A_1,\ldots,A_n)\in\Pi(M,n)\) with
\(v(A_i)\geq T_i\) for every \(i\). Chakraborty, Segal-Halevi and
Suksompong~\cite[Definition~4.2 and the discussion following it]{css2024}
observe that with equal entitlements the OMMS is the ordinary maximin
share. Under a common valuation, an optimal partition for that share
serves all agents. They ask whether existence extends to unequal
entitlements under a common valuation.

\begin{theorem}\label{thm:threshold}
For every integer \(n\geq 3\), there is a finite instance with \(n\)
agents, a common additive valuation with strictly positive integer
item values, and positive rational entitlements for which no OMMS
allocation exists, even though \(T_i=q_i V\) for every \(i\).
For \(n=1,2\), an OMMS allocation exists for every finite instance with
a common nonnegative additive valuation and positive entitlements.
\end{theorem}

Kurokawa, Procaccia and Wang~\cite[Sections~2.2--2.3]{kpw2018} use grid
slices to restrict bundles in their nonexistence proof for ordinary
maximin share allocations with equal entitlements and different
valuations. We use a rectangular grid with one valuation shared by all
agents. Its different axis lengths serve as denominators for certifying
individual guarantees. When no one length accommodates all the
entitlements, satisfying every guarantee would require bundles along
different axes, which intersect.

\section{Equal-valued partitions and grid slices}
\label{sec:grid}

For a fixed \(d\)-partition, the mean union value over the
\(\ell\)-element index sets is \((\ell/d)V\), since each part index
occurs in a fraction \(\ell/d\) of these sets. The minimum is at most the average,
so \(F_{\ell,d}\leq(\ell/d)V\) and
\begin{equation}
 T_i\leq q_i V.
 \label{eq:proportional}
\end{equation}
If a partition into \(d\) equal-valued parts has \(q_i d\) integral,
then taking \(\ell=q_i d\) certifies \(T_i=q_i V\).

The cases \(n=1,2\) follow directly. Give the only agent all the goods.
For two agents, give agent \(1\) a subset of value \(T_1\), which exists
by attainment. Its complement has value at least
\((1-q_1)V=q_2 V\geq T_2\). More generally, Babaioff, Ezra and
Feige~\cite[Proposition~3.7 and Observation~3.9]{bef2024} show that the
AnyPrice Share is at least the OMMS and that two agents with possibly
different additive valuations and arbitrary entitlements can both
receive their full AnyPrice Shares.

For integers \(k\geq 2\) and \(d_j\geq 2\), let
\(M=[d_1]\times\cdots\times[d_k]\) have one good per grid cell.
A slice on axis \(j\) is the set of cells with a given \(j\)-th
coordinate. Set \(m=|M|\).

\begin{lemma}\label{lem:grid}
There is a positive integer \(B\) and an additive valuation \(v\) with
strictly positive integer item values such that each slice on axis
\(j\) has value \((m/d_j)B\). Every subset of value divisible by \(B\)
is a union of slices on a single axis.
\end{lemma}

\begin{proof}
Set \(o=(d_1,\ldots,d_k)\), write \(I(x)=\{j:x_j\ne d_j\}\), and let
\(x^{(j)}\) be the cell obtained by replacing coordinate \(j\) of \(o\)
with \(x_j\). Let \(e_y\) be the unit vector indexed by cell \(y\).
Enumerate the cells with \(|I(x)|\geq 2\) in lexicographic order as
\(x_0,\ldots,x_{h-1}\). For each such cell \(x\), set
\[
 D_x=e_x-\sum_{j\in I(x)}e_{x^{(j)}}+(|I(x)|-1)e_o.
\]
With \(b=k+1\) and \(B=b^h\), define
\begin{equation}
 v(\{y\})=B+\sum_{s=0}^{h-1}b^sD_{x_s}(y).
 \label{eq:valuation}
\end{equation}
Each \(D_x\) sums to zero on every slice. For \(j\in I(x)\), on the
slice with coordinate \(x_j\) the entries at \(x\) and \(x^{(j)}\)
cancel. On the slice with coordinate \(d_j\), the other
\(|I(x)|-1\) negative entries cancel the entry at \(o\). For
\(j\notin I(x)\), all entries lie on the slice with coordinate \(d_j\)
and their total is zero. Thus every slice on axis \(j\) has value
\((m/d_j)B\) and \(V=mB\).

For \(S\subseteq M\), let \(f=\mathbf{1}_S\) and
\(c_x=\sum_{y\in S}D_x(y)\). The positive and negative masses of
\(D_x\) both have magnitude \(|I(x)|\), so \(|c_x|\leq k\). Therefore
\begin{equation}
 \bigl|v(S)-B\,|S|\bigr|\leq k\sum_{s=0}^{h-1}b^s=B-1.
 \label{eq:bound}
\end{equation}
For a singleton, this gives \(v(S)\geq 1\). If \(v(S)\) is divisible
by \(B\), the left side of \eqref{eq:bound} is a multiple of \(B\)
bounded by \(B-1\), so it is zero. If some
\(c_{x_s}\ne 0\), the term with the largest such index \(t\) has
magnitude at least \(b^t\), while the terms of smaller index have
combined magnitude at most \(k\sum_{s=0}^{t-1}b^s=b^t-1\).
This contradicts \(\sum_s b^s c_{x_s}=0\). Thus all \(c_{x_s}\) vanish,
which gives
\begin{equation}
 f(x)=f(o)+\sum_{j\in I(x)}\bigl(f(x^{(j)})-f(o)\bigr).
 \label{eq:indicator}
\end{equation}
This identity holds directly for \(|I(x)|\leq 1\). Every nonzero
difference in \eqref{eq:indicator} is \(1\) if \(f(o)=0\) and \(-1\)
if \(f(o)=1\). If two axes admitted nonzero differences, the cell
combining those two coordinate values and agreeing with \(o\) elsewhere
would have indicator \(2\) or \(-1\). Hence \(f\) depends on at most
one coordinate, so \(S\) is a union of slices on one axis.
\end{proof}

\section{Incompatible entitlements}
\label{sec:witnesses}

Use the valuation in Lemma~\ref{lem:grid}, and suppose each \(q_i\)
has \(q_i d_j\) integral for some axis \(j\). The slices on that axis
certify \(T_i=q_i V\) by \eqref{eq:proportional}. Because the shares
sum to \(V\), every bundle in an OMMS allocation would have to attain
its share exactly. Each \(T_i=q_i mB\) is a multiple of \(B\), since
\(m\) is divisible by any certifying axis length. By
Lemma~\ref{lem:grid}, a bundle of that value is a union of exactly
\(q_i d_j\) slices on some axis \(j\). Any two nonempty unions of
slices on different axes intersect, since one cell can have both
prescribed coordinates. All bundles in an OMMS allocation must
therefore use a common axis. Conversely, if \(q_i d_j\) is integral
for every \(i\) on one axis \(j\), assigning \(q_i d_j\) of its slices
to each agent gives an OMMS allocation because \(\sum_i q_i d_j=d_j\).

\subsection{A counterexample for every agent count from three onward}
\label{sec:family}

For \(n\geq 3\), choose a positive odd integer \(r\) with
\(11r\geq n-2\). Take the grid of shape \((6,10,15r)\) and set
\begin{equation}
 q_1=\frac{1}{6},\qquad q_2=\frac{1}{10},\qquad
 q_i=\frac{a_i}{15r}\quad(3\leq i\leq n),
 \label{eq:family}
\end{equation}
where the \(a_i\) are positive integers summing to \(11r\). Such
integers exist by the choice of \(r\), and the entitlements sum to
one. Each \(q_i\) is certified by the slices along the axis with the
corresponding denominator in \eqref{eq:family}. Since \(6\nmid 10\),
\(10\nmid 6\), and \(15r\) is odd, agents \(1\)
and \(2\) require the first and second axes, respectively, and their
bundles must intersect. This proves the negative part of
Theorem~\ref{thm:threshold}. Taking \(r=1\) and \(a_3=11\) gives the
three-agent witness on \(900\) goods.

\subsection{A 24-good illustration}
\label{sec:compact}

Take \([4]\times[6]\) with entitlements
\((1/4,1/4,1/6,1/3)\). The first two agents each require one slice on
the length-four axis, worth \(6B\). The third and fourth agents
require, respectively, one and two slices on the length-six axis,
worth \(4B\) and \(8B\). The two types of slices intersect, so even
the first and third agents cannot receive disjoint bundles at their
shares.

\section*{Data and code availability}
The supplementary archive \texttt{supplement.zip} contains the verification script \texttt{check\_witnesses.py}, which reconstructs both grid valuations, verifies all slice values, and enumerates all exact-demand bundles for the 24-good example.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}